\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}

\numberwithin{equation}{section}

\usepackage{esint,bm,mathrsfs}

\title[Sharp growth and the Orlicz endpoint in L\'epingle's inequality]{Sharp Growth and the Orlicz Endpoint in L\'epingle's Inequality}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Sharp Growth and the Orlicz Endpoint in Lépingle's Inequality},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
We answer Zorin-Kranich's endpoint questions for Hilbert-valued martingales: the optimal unweighted \(L^p\) (\(1<p<\infty\)) and weak \((1,1)\) \(r\)-variation constants grow as \(\sqrt{\log(2+(r-2)^{-1})}\) as \(r\downarrow2\). The weighted upper bound has the same order times \([w]_{A_p}^{\max(1,1/(p-1))}\), and the strong weighted and weak unweighted estimates extend to the critical gauge \(u^2/\log\log(1/u)\) near zero, with sharp logarithmic power.
\end{abstract}
\maketitle

\section{Introduction}
The martingale variation inequalities of L\'epingle and Pisier--Xu \cite{L,PX} control oscillation beyond the quadratic exponent. See also Bourgain \cite{B} for the role of variation in ergodic theory. Zorin-Kranich \cite[Theorem 1.1]{Z} obtained a weighted variation bound growing as $\sqrt{r/(r-2)}$. The Gaussian lower bound in Remark 1.3 there, based on Qian's work \cite{Q}, grows only as the square root of a logarithm. Remark 1.4 and \cite[slide 5]{W} discuss the related endpoint suggested by Taylor's Brownian variation gauge \cite{T}. We obtain the matching order and a norm inequality for the critical gauge.

We begin with a scalar estimate that assigns a partition interval to its length scale. Continuous interpolation is used only for the unweighted estimate. The weight enters later through stopping times of the given filtration. Finally we replace Brownian time by the trace of quadratic variation and prove a modular estimate directly at the endpoint.

For a sequence or continuous path $m$ with ordered time set $I$, use the homogeneous seminorm
\[
 V^r(m;I)=\sup_{\pi\subset I}
              \left(\sum_{j=1}^{|\pi|-1}|m_{\pi_{j+1}}-
                                          m_{\pi_j}|^r\right)^{1/r}
\]
where the supremum is over finite increasing partitions. Put
\(A_r=\sqrt{\log(2+(r-2)^{-1})}\).
Let $H$ be a separable real or complex Hilbert space and $M_n=E_n f$ for an integrable $H$-valued input on an arbitrary discrete filtered probability space. Write $E_n=E[\,\cdot\mid\mathcal F_n]$. For $1<p<\infty$ let $0<w<\infty$ almost surely and put
\[
 Q_p(w)=[w]_{A_p}=\sup_n\|(E_n w)(E_n w^{-1/(p-1)})^{p-1}\|_\infty,\qquad
 \gamma_p=\max\{1,1/(p-1)\}.
\]
We assume $Q_p(w)<\infty$. All estimates are uniform in the filtration, time horizon and dimension.

\begin{theorem}\label{thm:growth}
For $r>2$ and $1<p<\infty$,
\[
 \|V^r M\|_{L^p(w)}\le C_p A_r Q_p(w)^{\gamma_p}\|f\|_{L^p(w;H)},\qquad
 \|V^r M\|_{L^{1,\infty}}\le C A_r\|f\|_{L^1(H)}.
\]
For $w=1$ the order $A_r$ in both bounds is optimal as $r\downarrow2$, even for finite real martingales with independent Gaussian increments.
\end{theorem}

Put $L(u)=\log\log(e^e+1/u)$ and $\Psi_\alpha(u)=\int_0^u 2tL(t)^{-\alpha}\,dt$ for $\alpha\ge0$. Write $\Psi=\Psi_1$. For a gauge $\Phi$ use
\[
 V^\Phi M=\sup_\pi\inf\{b>0:\textstyle\sum_{v\in\Delta_\pi M}\Phi(|v|/b)\le1\},
\]
where increments are counted with multiplicity.
\begin{theorem}\label{thm:endpoint}
For $1<p<\infty$,
\[
 \|V^\Psi M\|_{L^p(w)}\le C_p Q_p(w)^{\gamma_p}\|f\|_{L^p(w;H)},\qquad
 \|V^\Psi M\|_{L^{1,\infty}}\le C\|f\|_{L^1(H)}.
\]
For $0\le\alpha<1$ both estimates with $\Psi_\alpha$ fail already for $w=1$ and finite real Gaussian martingales.
\end{theorem}

For Theorem~\ref{thm:growth} it suffices to consider \(2<r\le 3\); for $r>3$ use monotonicity of $V^r$ and $A_r$ bounded below by \(\sqrt{\log 2}\).

\section{Unweighted scalar estimates by interval length}

For standard real Brownian \(B_t\) on [0,1], each $x\in[0,1]$, and integer $k\ge 0$, define
\[
 O_k(x)=2^{k/2}\sup_{s,t\in[0,1]\cap[x-2^{-k},x+2^{-k}]}
                         |B_t-B_s|,
 \quad
 Z_r(x)=\sup_{k\ge0}2^{-k(r-2)/(2r)}O_k(x).
\]
All quantities are measurable (continuous paths and countable dense times for the suprema; moving interval endpoints preserve measurability). For each nondegenerate interval $[s,t]$ of a partition we have \(h=t-s\in(2^{-k-1},2^{-k}]\) for a unique $k\ge 0$. For \emph{every} $x\in[s,t]$,
\[
 |B_t-B_s|^r \le 2^{-kr/2}O_k(x)^r
         \le 2h\, Z_r(x)^r .
\]
For a fixed interval, the preceding assertion holds for every $x$ because both endpoints are at distance at most $h\le2^{-k}$ from $x$. Also $2^{-kr/2}=2^{-k}2^{-k(r-2)/2}\le2h\,2^{-k(r-2)/2}$. Integrating the resulting inequality and dividing by $h$ gives
\[
 |B_t-B_s|^r\le2\int_s^t Z_r(x)^r dx .
\]
For any $\pi=\{t_0<\cdots<t_m\}$, add these inequalities:
\[
 \sum_{i=1}^m|B_{t_i}-B_{t_{i-1}}|^r
 \le2\sum_{i=1}^m\int_{t_{i-1}}^{t_i}Z_r(x)^r dx
 =2\int_{t_0}^{t_m}Z_r(x)^r dx .
\]
The right-hand side is bounded by the same integral on $[0,1]$ for all partitions; no chosen endpoint or greedy level is charged twice. Take the supremum over all finite partitions to obtain the deterministic path inequality
\[
                        (V^r B)^r\le 2\int_0^1 Z_r(x)^r dx .  \tag{U1}
\]

At every fixed $x$,$k$, \(P(O_k(x)>u)\le C e^{-c u^2 }\) for $u\ge 1$ with absolute constants. Indeed the oscillation on that deterministic interval is bounded by twice the maximum absolute increment from its left endpoint, and the interval length $\le 2^{1-k}$; use Brownian scaling and the reflection principle. A union bound, with \(\epsilon=r-2\in (0,1]\), yields
\[
 P(Z_r(x)>u)\le C\sum_{k\ge0}
                e^{-c u^2  2^{k\epsilon/r}}
              \le C\epsilon^{-1}e^{-c' u^2 },\quad u\ge1 .       \tag{U2}
\]
Indeed $2^{k\epsilon/r}\ge1+(\log 2)k\epsilon/r$ and $(1-e^{-x})^{-1}\le1+x^{-1}$ for $x>0$. Thus for $u\ge1$ and $2<r\le3$,
\[
 \sum_{k\ge0}e^{-cu^2 2^{k\epsilon/r}}
 \le e^{-cu^2}\left(1+\frac{r}{c(\log 2)u^2\epsilon}\right)
 \le C\epsilon^{-1}e^{-c'u^2}.
\]
Here is the tail integration in detail. Put $H=\log(2+\epsilon^{-1})$ and choose $b=C_1\sqrt H\ge1$ with $c'b^2/2\ge\log(C/\epsilon)$. For $u\ge b$,
$C\epsilon^{-1}e^{-c'u^2}\le e^{-c'u^2/2}$. Consequently for any $q\ge1$,
\[
\begin{aligned}
 E Z_r(x)^q
 &=q\int_0^\infty u^{q-1}P(Z_r(x)>u)du\\
 &\le b^q+q\int_b^\infty u^{q-1}e^{-c'u^2/2}du
 \le C_q H^{q/2}.
\end{aligned}
\]
This proves that the tail estimate with the minimum of one and (U2) yields
\[
 \|Z_r(x)\|_{L^q(P)}\le C_q A_r
\]
for any fixed finite \(q\ge 1\), uniformly in $x$. For $q=\max(p,3)$ and $2<r\le3$, Minkowski in $L^{q/r}$ (whose exponent is at least one) gives
\[
 \|V^rB\|_q^r=\|(V^r B)^r\|_{q/r}
 \le2\left\|\int_0^1Z_r(x)^r dx\right\|_{q/r}
 \le2\int_0^1\|Z_r(x)\|_q^r dx
 \le2(C_q A_r)^r.
\]
Since $q\ge p$ and the measure is a probability, the same bound after taking $r$th roots holds in $L^p$. For $r>3$, a finite list's $\ell^r$ norm is no larger than its $\ell^3$ norm, while $A_r\ge\sqrt{\log 2}$, so the same form follows with a fixed larger constant. This proves, for every fixed $p\ge 1$,
\[
       \|V^r(B;[0,T])\|_{L^p(P)}\le C_p A_r \sqrt T
                    \quad (T>0),                             \tag{U3}
\]
using Brownian scaling. Each $O_k$ is estimated at a deterministic $x$ and scale before integration.

\subsection*{Stopping the Brownian path}

Let $B$ be Brownian motion relative to a filtration satisfying usual conditions, and \(\tau\) a stopping time. For every $p>0$ (only $p\ge 1$ needed below; use $q\ge 1$ in deterministic estimate) the good-$\lambda $ estimate gives
\[
       \|V^r(B;[0,\tau])\|_p
              \le C_p A_r\|\sqrt{\tau}\|_p .                  \tag{U4}
\]
We give all temporal details.

First suppose \(\tau\le T_0\) a.s. Fix $r_0$ with \(2<r_0<r\). By (U3), the path \(V^{r_0}\) is finite a.s. on [0,$T$] for every integer $T$, simultaneously. For such paths, short-interval \(V^r\) satisfies
\[
 V^r(B;[u,v])^r\le
  (\operatorname{osc}_{[u,v]}B)^{r-r_0} V^{r_0}(B;[0,T])^{r_0}
\]
and tends uniformly to zero as $v- u\downarrow 0$ on compact intervals. The variation is monotone in the time horizon: a partition on the shorter interval is also one on the longer interval, with zero additional cost if no further increments are needed. The usual subadditivity under splitting an interval,
\(
 V^r(B;[0,t])\le V^r(B;[0,s])+V^r(B;[s,t]),
\)
is proved by splitting each original partition increment at $s$ and applying Minkowski to the two clipped increment lists; each list costs at most its block variation. Thus \(U(t)=V^r(B;[0,t])\) is continuous and nondecreasing, and adapted by rational-partition approximation including $t$. The first crossing \(\eta=\inf\{t:U(t)\ge\lambda\}\) is a stopping time with $U(\eta )=\lambda $ on $\eta <\infty $.

On the event \(U(\tau)>2\lambda\) and \(\sqrt{\tau}\le\delta\lambda/A_r\), necessarily $\eta \le \tau $ and the future variation on $[\eta,\tau]$ exceeds $\lambda $. Also $\tau - \eta \le T_\lambda=(\delta\lambda/A_r)^2$. By strong Markov at $\eta $ and (U3) with $p=2$, Markov's inequality gives
\[
 P(V^r(B;[\eta,\eta+T_\lambda])>\lambda\mid\mathcal F_\eta)
 \le C\delta^2
\]
on $\eta $ finite. The event $\eta \le \tau $ is \(\mathcal F_\eta\)-measurable (usual stopping-time event property). Thus
\[
 P(U(\tau)>2\lambda)
 \le P(\sqrt{\tau}>\delta\lambda/A_r)
      + C\delta^2 P(U(\tau)\ge\lambda).
\]
The layer integration can be written without any unspecified constants. For a nonnegative random variable $X$, Tonelli gives $E X^p=\int_0^\infty p\lambda^{p-1}P(X>\lambda)d\lambda$. Thus
\[
\begin{aligned}
 \int_0^\infty p\lambda^{p-1}P(U(\tau)>2\lambda)d\lambda&=2^{-p}E U(\tau)^p,\\
 \int_0^\infty p\lambda^{p-1}P(\sqrt\tau>\delta\lambda/A_r)d\lambda
 &=(A_r/\delta)^pE\tau^{p/2}.
\end{aligned}
\]
Replacing $\ge$ by $>$ has no effect in the layer integral, since for each realization the possible equality holds at one threshold only. The result is
\[
 2^{-p}E U(\tau)^p
   \le (A_r/\delta)^p E\tau^{p/2}
                    + C\delta^2 E U(\tau)^p .
\]
Integrability for bounded $\tau $ follows from (U3) for $p\ge1$ at $T_0$. For $0<p<1$ use $\|U(\tau)\|_p\le\|U(T_0)\|_1<\infty$. Choose $\delta $ depending only on $p$ with \(C\delta^2\le2^{-p-1}\) and absorb. General $\tau $ follows by truncating $\tau $ at integers and monotone convergence; (U4) includes the infinite RHS case. For $\tau $ finite the path values and variations converge by the interval definitions. 
\subsection*{Continuous martingales and embedding every finite real martingale}

For a continuous real martingale $N$ on a finite horizon $T$, subtract $N_0$. By the standard Dambis--Dubins--Schwarz time-change theorem (extend the continuous martingale after $T$ on a product space by independent Brownian increments, if needed, to make the quadratic variation unbounded), there is a Brownian motion $B$ in the time-changed filtration such that
\[
 N_t-N_0=B_{\langle N\rangle_t},\qquad
 \tau=\langle N\rangle_T
\]
is a stopping time in that filtration. The inverse time change is the usual right-continuous generalized inverse; continuous real martingales are constant on each interval on which their bracket is constant. Thus the time-changed path identity holds including any flat segments, and the increasing continuous bracket covers [0,$\tau $]. In particular the variation of $N$ is at most that of the Brownian path on [0,$\tau $].

For \(p>1\), scalar Burkholder--Davis--Gundy and Doob give
\[
 \|\sqrt{\langle N\rangle_T}\|_p
    \le C_p\|\sup_{0\le t\le T}|N_t-N_0|\|_p
    \le C_p\|N_T\|_p .
\]
Apply (U4). Thus
\[
             \|V^r N\|_p\le C_p A_r\|N_T\|_p .                \tag{U5}
\]

Every finite integrable real discrete martingale \(M_0,\dots,M_n\) has a continuous martingale interpolation on a new probability space with the same joint law at integer times and same final distribution.

Pass first to the joint law of the real vector \((M_0,\dots,M_n)\) on \(\mathbb R^{n+1}\). Its coordinate process is a martingale for its natural filtration because conditioning on the smaller history preserves the given martingale property. Its Borel regular conditional laws of \(M_{j+1}\) given the past history \(h=(M_0,\dots,M_j)\) have measurable conditional quantile functions \(Q_j(h,u)\), $0<u<1$. These may be constructed as the infimum of rational $x$ with conditional distribution function at $x\ge u$ (irrelevant null exceptional histories can be assigned arbitrary functions). Under uniform $u$ they have the specified conditional law. For almost every $h$, the conditional expectation of the new coordinate is its last entry, and the conditional absolute expectation is finite.

On the new space sample $D_0$ with the law of $M_0$, independent of a single standard Brownian $W$ on [0,$n$]. Recursively set
\[
 D_{j+1}=Q_j((D_0,\dots,D_j),\,\Phi(W_{j+1}-W_j)),
\]
where $\Phi$ is the standard Gaussian distribution function. Independent Brownian unit increments generate independent uniform seeds. The joint law of the $D$'s is exactly the old one: for bounded Borel $\varphi$ of the first $j+2$ coordinates, independence of the next Gaussian increment yields
\[
 E\varphi(D_0,\ldots,D_{j+1})=
 E\int_0^1\varphi(D_0,\ldots,D_j,Q_j((D_0,\ldots,D_j),u))du.
\]
Induction on $j$, starting with $D_0\overset d=M_0$, identifies this expectation with the conditional distribution integral for $M_0,\ldots,M_{j+1}$. This proves equality of the finite joint laws. In the usual augmented filtration of $W$ enlarged at time zero by $D_0$, put \(N_t=E[D_n|\mathcal G_t]\). At each integer $j$ all $D_0,\dots,D_j$ are known; future Brownian unit increments are independent of the full \(\mathcal G_j\), so the conditional law of $D_{j+1},\dots,D_n$ depends only on the $D$ history. The natural martingale property therefore gives
\[
                         N_j=D_j \quad\text{a.s.}            \tag{U6}
\]
including $N_n=D_n$. The enlarged Brownian filtration admits continuous versions of all uniformly integrable martingales (Brownian martingale representation after independent initial enlargement). More explicitly, on each block [$j$,$j+1$], the process $N_t$ is the conditional expectation of $D_{j+1}$ given the already observed $D$ history and current Brownian partial increment; the conditional Brownian expectation is the usual heat smoothing of the integrable terminal quantile as a function of one Gaussian coordinate. This is continuous in the open block. The closed martingale has endpoint limits equal to its conditional expectation at $j$ and the terminal $D_{j+1}$ at $j+1$; Brownian filtration has no information jump at these times, or use the standard continuous version from representation. The adjacent blocks thus agree at every integer time. We apply the interpolation to unweighted estimates and perform the weighted stopping argument on the original filtration.

By (U6), the finite discrete variation is bounded by the corresponding continuous variation; (U5) proves the strong estimate for any finite real martingale. In an arbitrary filtered probability space, \(M_n=E_n f\) has terminal at finite horizon \(E_N f\) with norm $\le\|f\|_p$, so monotone convergence over $N$ proves the infinite-time statement.

\subsection*{The weak endpoint}

Take a finite integrable discrete real martingale and its continuous closed-martingale interpolation $N$. Center \(L_t=N_t-N_0\), so $E$|$L_T$|$\le 2E$|$N_T$|. Given $\lambda >0$, set \(b=\lambda/A_r\), and let \(\sigma\) be the first time |$L$|$\ge b$, capped at the terminal horizon. Doob's weak $L^1 $ inequality for the continuous nonnegative submartingale |$L$| gives \(P(\sup|L|\ge b)\le E|L_T|/b\). The stopped process \(L^\sigma\) is a true martingale (UI and bounded horizon) and, by continuity/no overshoot, has |$L_\sigma $|$\le b$, with
\[
 E|L_\sigma |^2 \le b E|L_\sigma |\le b E|L_T|.
\]
Here optional Jensen gives the last bound. On the event no crossing occurs its path equals that of $L$, and therefore the already proved $p=2$ estimate for bounded continuous martingales yields
\[
 P(V^r L>\lambda)
 \le E|L_T|/b+\lambda^{-2}\|V^r L^\sigma\|_2^2 
 \le C A_r E|N_T|/\lambda.
\]
The continuous stopping argument bounds the discrete variation even for paths with jumps. Infinite-time follows from monotonicity of finite variations. Complex scalar follows by real/imaginary splitting, and the weak bound by a union bound.

\subsection*{A Gaussian lower bound}

The lower bound in \cite[Remark 1.3]{Z} relies on a result of Qian \cite{Q}. We also obtain a direct lower bound for every fixed \(1\le p<\infty\), including a weak-$L^1$ ratio, using the same physical interval allocation.

Choose \(J=\lfloor1/(r-2)\rfloor\) for \(r-2\) sufficiently small. Let $B$ be standard Brownian motion on [0,1], and restrict to the finite martingale sampled at all dyadic times of mesh \(2^{-J}\) (terminal $B_1$). For $x$ off the finite dyadic endpoints, let $I_k(x)$ be its unique dyadic containing interval of length \(2^{-k}\), \(1\le k\le J\), and $Z_k(x)=\Delta B(I_k(x))/\sqrt{|I_k(x)|}$. For fixed $x$ these are standard Gaussians with the exact nested identity
\[
              Z_k(x)=2^{-1/2}(Z_{k+1}(x)+G_k(x)),
                     \qquad k<J ,
\]
where the normalized Brownian increments $G_k(x)$ on the disjoint sibling intervals are independent standard real Gaussians. The independence only of the sibling increments is needed. Consequently if every \(|Z_k|\le u\) then every \(|G_k|\le(1+\sqrt2)u\). Put \(u=c\sqrt{\log(J+1)}\) with $c=1/4$. Since $c(1+\sqrt2)<\sqrt2$, the Gaussian lower bound $P(|G|>a)\gtrsim e^{-a^2/2}/(1+a)$ gives
\[
 (J-1)P(|G|>(1+\sqrt2)u)\longrightarrow\infty.
\]
By independence the probability that all sibling increments satisfy the upper bound tends to zero. In particular, uniformly in $x$ for large $J$,
\[
 P\{\exists k\le J:|\Delta B(I_k(x))|\ge u\sqrt{|I_k(x)|}\}
       \ge c_0>0.
\]
Call every dyadic interval I at those levels satisfying that bound good. The union of all good intervals has expected length at least $c_0$ by Fubini. Since its length is $\le 1$, it has length $\ge c_0$/2 with absolute positive probability. On every path take the maximal good intervals by inclusion; they are disjoint except endpoints and cover the union. Include their endpoints in an ordered mesh partition (no other selected point lies in the interior of a maximal good interval). Each such interval contributes its actual increment to variation. Then
\[
 (V^r B_{\rm mesh})^r
  \ge u^r \sum_{I\ {\rm maximal\ good}} |I|^{r/2}
  \ge 2^{-J(r-2)/2} u^r \sum_{I\ {\rm maximal\ good}}|I|.
\]
The first factor is bounded below by an absolute positive constant since $J(r- 2)\le 1$. Thus the actual finite Gaussian-increment martingale has \(V^r\ge c\sqrt{\log(J+1)}\) with probability bounded below. Its terminal $B_1$ has constant norm for fixed $p$ and constant $L^1 $ norm. This gives the desired lower bound for every $p$ and weak $L^1 $. In particular $w=1$ also proves the weighted $r$-growth cannot be improved. For $r\ge2+\epsilon_0$ the quantity $A_r$ is bounded in terms of $\epsilon_0$. A two-step martingale with $M_0=0$ and $M_1=\pm1$ with equal probabilities has $V^r M=1$ identically. Its strong and weak norm ratios both equal one, giving a positive lower bound throughout that range.

\section{Sparse domination and weights on the original filtration}

Let \(1<p<\infty\), \(r>2\),
\(A_r=\sqrt{\log(2+(r-2)^{-1})}\),
and \(M_n=E[f\mid\mathcal F_n]\) on an arbitrary filtered probability space. Let $0<w<\infty$ almost surely be a martingale \(A_p\) weight:
\[
 \sigma=w^{-1/(p-1)},\qquad
 Q_p(w)=\operatorname*{ess\,sup}_{n,\omega}
                 E_nw(E_n\sigma)^{p-1}<\infty.
\]
Normalize expectations by the original underlying probability; all weights are final random variables, not weight-dependent conditional filtrations in this definition. Then
\[
 \boxed{\|V^r M\|_{L^p(w)}\le
        C_p A_r Q_p(w)^{\max(1,1/(p-1))}\|f\|_{L^p(w)}.}      \tag{W1}
\]

For clarity first take a finite horizon $N$, and \(f\in L^1\) (one may take $f$ already \(\mathcal F_N\)-measurable; if not, include it as the terminal variable and take conditional means of it). Write \(F_n=E_n|f|\) for the nonnegative conditional mean, distinct from the filtration $\mathcal F_n$. Let \(V_{[m,n]}^r M=V^r((M_k)_{m\le k\le n})\), initially zero when $m=n$. Set \(\tau_0=0\). On the event \(\tau_j<\infty\), let the next stopping time be the first integer \(n>\tau_j\), \(n\le N\), where either
\[
       F_n>K F_{\tau_j}
       \quad\text{or}\quad
       V^r_{[\tau_j,n]}M>K A_r F_{\tau_j}.                   \tag{W2}
\]
Use \(+\infty\) when none occurs and on inactive paths. The variation up to $n$ is a finite supremum over partitions of an adapted finite sequence, so (W2) defines stopping times. Each stopping time advances at least one index. On \(F_{\tau_j}=0\), all subsequent $F_n$ and $M_n$ vanish a.s. on that event (nonnegativity and conditional expectation), so no further stop is needed; if at the terminal index no later stop can occur.

\subsection*{Conditional weak type and overshoot}

For a bounded-horizon stopping time \(\tau\), the earlier unweighted weak theorem and conditional Doob imply
\[
 P\{\,\exists n>\tau:\ F_n>K F_\tau\ \text{or}\
 V^r_{[\tau,N]}M>K A_r F_\tau \mid\mathcal F_\tau\,\}
 \le C/K                                                         \tag{W3}
\]
on \(\tau\le N\). To justify the conditional weak estimate without disintegrating the original space, take any \(D\in\mathcal F_\tau\) contained where \(0<F_\tau<\infty,\tau\le N\). Restrict the probability space to $D$, renormalizing. The future filtration \( \mathcal F_{(\tau+k)\wedge N}\) restricted to $D$ is increasing, with terminal variable \(g=f/F_\tau\). On the original $D$,
\[
 E[|g|\mid\mathcal F_\tau]=1,\quad
 E[g\mid\mathcal F_n]=M_n/F_\tau \ \ (n\ge\tau)
\]
where for a random \(\tau\) the last assertion is read with the future stopped filtration. It follows by the conditional-expectation pull-out property for the \(\mathcal F_\tau\)-measurable factor. This also proves integrability of $g$ on $D$. On this restricted space the weak $L^1 $ theorem of Section 2 is applicable to \((E_{(\tau+k)\wedge N}g)_k\); the probability cost divided by \(P(D)\) is at most \(C/K\). For the $F$ maximal part use conditional Doob on $|g|$. As this holds for every $D$, it proves (W3); the zero-$F$ event was handled separately. If \(\tau_j\) can be infinite, apply the same argument on its active event by cap at $N$. For the variation event use that the weak estimate on the restricted measure reads
\[
 P_D(V^r(E_{(\tau+k)\wedge N}g)>K A_r)
 \le\frac{C A_r E_D|g|}{K A_r}=C/K.
\]
Doob gives $P_D(\sup_{k}E_{(\tau+k)\wedge N}|g|>K)\le1/K$. Add these probabilities on $D$, multiply by $P(D)$, and use the defining property of conditional expectation to obtain (W3). Choose an absolute $K$ sufficiently large to get
\[
 P(\tau_{j+1}<\infty\mid\mathcal F_{\tau_j})
              \le\tfrac12 \quad\text{on }A_j=\{\tau_j<\infty\}.
                                                                    \tag{W4}
\]
In particular \(E_j=A_j\setminus A_{j+1}\) are disjoint and
\(E[\mathbf{1}_{E_j}\mid\mathcal F_{\tau_j}]\ge \mathbf{1}_{A_j}/2\).
Here one may define \(\mathcal F_{\tau_j}\) on infinity in the usual bounded-horizon extension; all terms are masked by \(A_j\).

We now prove a genuine pointwise sparse bound that retains all discrete overshoots. If $\tau_{j+1}$ is finite, then all times $n$ from $\tau_j$ to $\tau_{j+1}- 1$ satisfy both non-strict complementary bounds in (W2), so
\[
 V^r_{[\tau_j,\tau_{j+1}]}M
 \le K A_r F_{\tau_j}+|M_{\tau_{j+1}}-M_{\tau_{j+1}-1}|
 \le C K A_r F_{\tau_j}+F_{\tau_{j+1}}.
\]
Indeed \( |M_n|\le F_n\) and \(F_{\tau_{j+1}-1}\le K F_{\tau_j}\), with the statement also true when the previous time is exactly $\tau_j$. If the next stop is infinity, the last interval $[\tau_j,N]$ costs at most \(K A_r F_{\tau_j}\), since no crossing occurs. This includes $\tau_j=N$, where the variation is zero and no term is required. The starting point at time zero causes no overshoot and lies in \(A_0\).

Variation over concatenated blocks is at most the sum of their variations (split every original partition increment at block boundaries, then apply Minkowski to the clipped lists). Sum the above costs, including crossing increments, over the finitely many stops on each path. Since \(A_r\ge\sqrt{\log 2}\), this yields
\[
 V^r M \le C A_r\,S f,\qquad
 S f=\sum_{j\ge0}\mathbf{1}_{A_j}E_{\tau_j}|f|.                       \tag{W5}
\]
The \(F_{\tau_{j+1}}\) term is paid exactly once by the next active node, with the conditional probability in (W4) providing sparsity on the given filtration.

\subsection*{The weighted sparse estimate}

For every such family of stopping times (even if generated from $f$), regard \(S\) as its associated positive linear averaging operator on nonnegative inputs, keeping the stopping family fixed. We show
\[
 \|S\|_{L^p(w)\to L^p(w)}
          \le C_p Q_p(w)^{\max(1,1/(p-1))}.                  \tag{W6}
\]
This proof is short and verifies the exact weight convention.

First $p\ge 2$. Let nonnegative functions \(F\in L^p(\sigma)\), \(G\in L^{p'}(w)\). Write the input \(F\sigma\) and pair output against \(G w\). Stop notation is always masked by \(A_j\). Conditional self-adjointness gives
\[
 \int S(F\sigma)\,G w\,dP
 =\sum_j\int_{A_j} E_{\tau_j}(F\sigma)E_{\tau_j}(Gw)\,dP .
\]
Since the martingale \(A_p\) inequality holds at every deterministic time, it also holds at the stopping \(\tau_j\) on \(A_j\), pointwise there. Therefore
\[
 E_{\tau_j}(F\sigma)E_{\tau_j}(Gw)
 \le Q_p(w)(E_{\tau_j}^\sigma F)(E_{\tau_j}^w G)
                                 (E_{\tau_j}\sigma)^{2-p}.
\]
The notation \(E_\tau^\sigma F=E_\tau(F\sigma)/E_\tau\sigma\) is the genuine conditional expectation under finite measure \(\sigma\,dP\), and analogously $w$. The denominators are positive wherever needed.

On \(A_j\), put \(b=E_{\tau_j}\mathbf{1}_{E_j}\ge1/2\). For a nonnegative random variable $X$ write
\[
 \mathcal E_j X=b^{-1}E_{\tau_j}[\mathbf{1}_{E_j}X].
\]
This is a positive conditional average with $\mathcal E_j1=1$. Applying conditional Jensen to $x^{2-p}$ and then undoing the normalization gives
\[
\begin{aligned}
 E_{\tau_j}[\mathbf{1}_{E_j}\sigma^{2-p}]
 &=b\mathcal E_j(\sigma^{2-p})\\
 &\ge b\big(b^{-1}E_{\tau_j}[\mathbf{1}_{E_j}\sigma]\big)^{2-p}\\
 &=b^{p-1}\big(E_{\tau_j}[\mathbf{1}_{E_j}\sigma]\big)^{2-p}\\
 &\ge 2^{-(p-1)}(E_{\tau_j}\sigma)^{2-p}.
\end{aligned}
\]
The last exponent is nonpositive, so reducing the conditional $\sigma $ mass enlarges the term; this is essential. For $p=2$ the expression is simply $b\ge 1$/2. Pull the other conditional factors through this average and sum over $j$. The precise substitution is
\[
\begin{aligned}
\sum_j\int_{A_j} E^\sigma_{\tau_j}F\,E^w_{\tau_j}G\,(E_{\tau_j}\sigma)^{2-p}dP
&\le2^{p-1}\sum_j\int_{A_j}E^\sigma_{\tau_j}F\,E^w_{\tau_j}G\,E_{\tau_j}[\mathbf1_{E_j}\sigma^{2-p}]dP\\
&=2^{p-1}\sum_j\int_{E_j}E^\sigma_{\tau_j}F\,E^w_{\tau_j}G\,\sigma^{2-p}dP .
\end{aligned}
\]
Here the equality is conditional self-adjointness, not comparison of two distinct weighted filtrations. Since $E_j$ disjoint we obtain
\[
 \int S(F\sigma)\,G w\,dP
 \le 2^{p-1}Q_p(w)
              \int M_\sigma F\,M_w G\,\sigma^{2-p}\,dP
\]
with \(M_\sigma\) and \(M_w\) the actual (all-level) Doob conditional maximal functions in their weighted measures. In fact \(\sigma^{2-p}=\sigma^{1/p}w^{1/p'}\) by the dual-weight definition. In full, using $w=\sigma^{-(p-1)}$,
\[
 \sigma^{1/p} w^{1/p'}=\sigma^{1/p-(p-1)^2/p}=\sigma^{2-p}.
\]
Ordinary H\"older in $P$, then Doob under the respective finite weighted measures, gives
\[
 \int M_\sigma F M_wG\,\sigma^{2-p}dP
 \le\left(\int (M_\sigma F)^p\sigma dP\right)^{1/p}
     \left(\int (M_wG)^{p'}wdP\right)^{1/p'}
 \le p'p\|F\|_{L^p(\sigma)}\|G\|_{L^{p'}(w)} .
\]
This yields the bound \(C_p Q_p(w)\|F\|_{L^p(\sigma)}\|G\|_{L^{p'}(w)}\). Since \(\|F\sigma\|_{L^p(w)}=\|F\|_{L^p(\sigma)}\) and \(\|G w\|_{L^{p'}(\sigma)}=\|G\|_{L^{p'}(w)}\), this proves (W6) for $p\ge 2$.

For $1<p<2$, the same positive operator \(S\) for the fixed stopping family is symmetric under the unweighted pairing (every \(\mathbf{1}_{A_j}\) is \(\mathcal F_{\tau_j}\)-measurable, so conditional averaging is self-adjoint with this mask). Apply the just-proved result to dual exponent $p'>2$ and dual weight $\sigma $. Its characteristic is \(Q_{p'}(\sigma)=Q_p(w)^{1/(p-1)}\). Duality between $L^p(w)$ and $L^{p'}(\sigma)$ under unweighted integration proves (W6).

For general weights all expressions can first be restricted to \(\mathcal F_0\)-measurable subsets where the conditional $w$ and $\sigma $ means are bounded; these exhaust the space up to null sets under finite positive $A_p$ conditions. Conditional expectations and all stops on those sets agree with the restriction of the filtration, and the $A_p$ bound remains unchanged. Then both weighted measures are finite and the Doob argument applies after normalization, without any dependence on the measure mass. An input in $L^p(w)$ is $L^1 $ on each such restriction by H\"older with $\sigma $. Truncation/exhaustion and monotone convergence/Fatou handle unbounded nonnegative pairing functions. This covers weight normalization subtleties without assuming \(\mathcal F_0\) trivial. Finite horizon allows all sparse sums to be finite; the same proof also works by monotone convergence for countably many nonnegative terms satisfying the same sparsity.

Combining (W5),(W6) proves (W1) at every finite horizon, with constants independent of horizon. Letting $N$ increase proves the full variation estimate. If the variation includes an initial-value term, ordinary conditional averaging at time zero is bounded on $L^p(w)$ by \(Q_p(w)^{1/p}\) from conditional H\"older; this is absorbed by the stated power and $A_r$. Complex scalar martingales can either be split into real/imaginary parts or use directly the weak bound derived by such splitting and the modulus throughout (W2).

\section{Hilbert martingales and the trace time change}

Let \(H\) be a real or complex separable Hilbert space. Use its norm in \(V^r\) and put \(A_r=\sqrt{\log(2+(r-2)^{-1})}\). Then for every martingale \(M_n=E_n f\) with values in $H$,
\[
 \|V^r M\|_{L^p(w)}
 \le C_p A_r Q_p(w)^{\max(1,1/(p-1))}\|f\|_{L^p(w;H)},
 \quad 1<p<\infty.
\]
The unweighted weak $(1,1)$ estimate \(C A_r\|f\|_{L^1(H)}\) holds as well. Sharpness in $r$ follows already by a one-dimensional Gaussian martingale along any fixed unit vector. It suffices first to prove finite-dimensional Euclidean targets.

\subsection*{Trace-quadratic-variation normalization and a conditional sub-Gaussian bound}

Let $N$ be an \(\mathbb R^d\)-valued continuous martingale on a finite time horizon $T$, subtract its initial value, and write
\[
                 C_t=\sum_{j=1}^d\langle N^j\rangle_t .
\]
This is the scalar trace of the matrix quadratic variation. If necessary extend the continuous local martingale beyond $T$ on an enlarged independent space by adding a one-dimensional Brownian motion in a fixed coordinate, so that the bracket trace is continuous, nondecreasing and tends to infinity. Use the standard continuous martingale time change \(t(s)=\inf\{t:C_t>s\}\) and \(\mathcal G_s=\mathcal F_{t(s)}\). The vector path \(\widehat N_s=N_{t(s)}\) is a continuous local martingale in the time-changed filtration, with trace of its bracket exactly $s$ (apply the time-change theorem to each coordinate and sum). On any interval of constancy of $C$ all coordinate martingales are constant, so the path is well-defined including such flat pieces. The time \(\tau=C_T\) is a stopping time in \(\mathcal G_s\), and \(N_t=\widehat N_{C_t}\) on the original horizon. The bracket may have arbitrary dynamic rank and off-diagonal covariance.

For any continuous \(\mathbb R^d\)-valued local martingale $L$ starting at zero and with total bracket trace at most $h$ on an interval, the following dimension-free maximal probability estimate holds:
\[
           P\{\sup |L_t|\ge u\}\le 2e^{-u^2 /(2h)}.             \tag{H1}
\]
It also holds conditionally after any stopping time when the future trace increment is bounded by deterministic $h$. Indeed \(\Phi(x)=\cosh(\lambda|x|)\) is \(C^2\) at zero, with Hessian \(\lambda^2  I\) there. At nonzero $x$ the radial Hessian eigenvalue is \(\lambda^2 \cosh(\lambda|x|)\) and the tangential eigenvalue is \(\lambda\sinh(\lambda|x|)/|x|\le\lambda^2 \cosh(\lambda|x|)\). Thus \(D^2\Phi\preceq \lambda^2  \Phi I\). Write $C^L=\sum_i\langle L^i\rangle$. The matrix-valued bracket is positive semidefinite, so it admits a density $A_t$ with respect to $dC^L_t$ satisfying $A_t\succeq0$ and $\operatorname{tr} A_t=1$ almost everywhere for this measure. Indeed the diagonal entries are absolutely continuous by definition, and positivity bounds each off-diagonal measure on any interval by the geometric mean of the two diagonal masses. The same inequality holds for Borel sets by positivity of the matrix measure. Consequently
\[
 \operatorname{tr}(A_t D^2\Phi(L_t))\le\lambda^2 \Phi(L_t)\operatorname{tr} A_t=\lambda^2 \Phi(L_t).
\]
For $Z_t=e^{-\lambda^2 C^L_t/2}\Phi(L_t)$ the finite-variation part in It\^o's formula is
\[
 \tfrac12 e^{-\lambda^2 C^L_t/2}
 \big[\operatorname{tr}(A_tD^2\Phi(L_t))-\lambda^2 \Phi(L_t)\big]\,dC^L_t\le0 .
\]
Thus $Z$ is a nonnegative local supermartingale. Localization followed by conditional Fatou gives the supermartingale inequality. After a stopping time apply the same computation to the increment process with its bracket reset to zero, so that the initial value of $Z$ is again one. Stop at first $\|L_t\|\ge u$ or the horizon. On the crossing event its value is at least \( \frac12 e^{\lambda u-\lambda^2  h/2}\). Optional stopping of the nonnegative supermartingale gives crossing probability (or conditional probability) $\le $\(2e^{-\lambda u+\lambda^2  h/2}\). Optimize $\lambda=u/h$. The case $h=0$ is trivial (constant path). This proves (H1) with no ambient-dimension dependence.

\subsection*{Conditional variation in trace time}

For the trace-clock martingale \(\widehat N\), and also after any of its stopping times $\eta $, the trace bracket of every deterministic interval of length $h$ is $h$. Conditional on \(\mathcal G_\eta\), the following bound holds for each deterministic $H>0$:
\[
 E[V^r(\widehat N;[\eta,\eta+H])^2\mid\mathcal G_\eta]
                                   \le C A_r^2  H .            \tag{H2}
\]
To prove the conditional estimate, use exactly the interval estimate (U1) for the rescaled vector path
\((\widehat N_{\eta+Hu}-\widehat N_\eta)/\sqrt H,\ 0\le u\le 1\).
It is a pathwise inequality for a normed-space path, using only disjoint partition lengths. Its localized oscillations $O_k$ are at most twice the max increments from the left endpoint of their deterministic-in-shifted-time interval, whose trace budget after rescaling is at most \(2^{1-k}\). For every fixed $u\in[0,1]$, each $k$, (H1) at the corresponding actual stopping left endpoint gives a sub-Gaussian $O_k$ tail conditionally on that endpoint filtration. By tower property it holds conditionally on \(\mathcal G_\eta\) as well. The union over $k$ and tail integration (U2) are valid conditionally as nonnegative estimates. In particular \(E[Z_r(u)^3|\mathcal G_\eta]\le C A_r^3\) for $r\le 3$. Conditional H\"older and Tonelli yield
\[
 E[(V^r)^2|\mathcal G_\eta]
 \le 2^{2/r}\left(\int_0^1
           E[Z_r(u)^r|\mathcal G_\eta]du\right)^{2/r}
 \le C A_r^2 
\]
in the rescaled units (for $2/r\le 1$, conditional Jensen applies). This proves (H2); if $\eta $ possibly unbounded, localize first and take limits, or apply it on its finite event. The relevant full deterministic-horizon $L^q$ estimates for any fixed $q\ge 1$, needed for bounded-horizon integrability, follow by the unconditional Minkowski argument (U3). Both statements for $r>3$ use monotonicity.

Apply the stopping argument of Section 2 to the path \(\widehat N\) and stopping time $\tau $, replacing the independent-future Brownian estimate by (H2). The first variation crossing is a genuine stopping time: continuous path finite \(V^{r_0}\) for $r_0\in (2,r)$ on compact clock intervals follows from the just-proved deterministic-window estimate, and the same short-interval interpolation proves continuity of accumulated $V^r$. Subadditivity and no overshoot give
\[
 P(V^r(\widehat N;[0,\tau])>2\lambda)
 \le P(\sqrt\tau>\delta\lambda/A_r)+C\delta^2 
                     P(V^r(\widehat N;[0,\tau])\ge\lambda).
\]
It uses (H2) conditional at the first crossing, on the event it precedes $\tau $ (measurable there), and the deterministic future horizon \((\delta\lambda/A_r)^2\). Exactly the same layer integration, first for bounded $\tau $ then monotone convergence, gives
\(\|V^r(\widehat N;[0,\tau])\|_p\le C_p A_r\|\sqrt\tau\|_p\).
On the original horizon \(N_t=\widehat N_{C_t}\). Classical Hilbert-space BDG is dimension-free:
\[
 \|\sqrt{C_T}\|_p\le C_p\|\sup_{t\le T}|N_t-N_0|\|_p
                                 \le C_p\|N_T\|_p
 \qquad(p>1);
\]
the latter is ordinary Doob on the norm. One can use the standard Hilbert BDG formulation, in which the quadratic variation is precisely the sum of coordinate brackets. Therefore the strong continuous estimate holds for all finite-dimensional Hilbert targets uniformly. 
\subsection*{Arbitrary finite-dimensional discrete martingale and weights}

For a finite vector martingale in \(\mathbb R^d\), pass to its joint finite-path law (standard Borel). The natural-history conditional laws of the next vector are Borel probability kernels. They can be sampled by independent uniform seeds at each step; e.g. sample each of its $d$ coordinates in order by successive scalar conditional quantiles using $d$ independent uniforms and the already sampled coordinates. Obtain these uniforms as standard-Gaussian CDFs of independent $d$-dimensional Brownian unit increments. As in (U6), take the closed conditional expectation of the final sampled vector in the augmented Brownian filtration enlarged by the independent sampled initial vector. At every integer time its expectation is exactly the sampled current vector, by the martingale property and independence of future increments; it is continuous componentwise on the whole finite horizon by the standard Brownian continuous-version theorem. This is a genuine vector continuous martingale interpolation with identical path law at integer times, no assumed covariance or step independence. The new strong continuous inequality proves the discrete one, uniformly in dimension.

For weak $(1,1)$, stop this continuous interpolating process (centered by its initial value) when its norm first reaches $\lambda/A_r$, exactly as in the scalar weak estimate. There is no overshoot by norm continuity; its stopped terminal norm squared is $\le (\lambda /A_r)$ times its stopped norm. Norm Jensen under bounded optional stopping and Doob weak $L^1$ give the same calculation. Thus the weak bound holds for vector discrete martingales in arbitrary original filtrations as well.

The sparse stop of the preceding weighted proof depends only on the path norm, triangle inequality, weak $L^1$ on a restricted original probability space, and terminal conditional expectation \(E_n|f|\) as size process. All these hypotheses now hold for the finite-dimensional vector martingale. The actual discrete crossing is bounded by \( E_{\tau_{j+1}}|f|+K E_{\tau_j}|f|\) exactly as before; the positive scalar stopping operator acts on \(|f|\) with the same weight estimate (W6). This proves the weighted estimate on the original filtration.

Finally for arbitrary separable Hilbert $H$ (real or complex, the latter by realification), project $f$ onto its first $m$ real orthonormal coordinates. Conditional expectation commutes with the finite-dimensional orthogonal projection, and every projected norm increases to the actual Hilbert norm as $m$ increases. For every fixed finite partition its \(\ell^r\) norm increases to the original partition norm; taking suprema yields convergence \(V^r(P_m M)\uparrow V^r(M)\), since increasing $m$ and then all partitions commute. The associated terminal norms are at most \(|f|\). Monotone convergence or the weak-level distribution limit proves the estimates on $H$ itself. Likewise an infinite martingale horizon is handled by increasing finite horizons. This completes the proof of Theorem~\ref{thm:growth}.\hfill\qedsymbol

\section{The critical Orlicz endpoint and sharpness}

Put
\[
 L(u)=\log\log(e^e+u^{-1}),\qquad
 \Psi(u)=\int_0^u\frac{2t}{L(t)}dt,\quad u>0,\quad \Psi(0)=0 .
\]
The function $L$ decreases and is at least one, so $2u/L(u)$ increases; $\Psi $ is continuous, strictly increasing, convex and unbounded with $\Psi (0)=0$, a genuine Young function. Moreover
\[
 c u^2 /L(u)\le\Psi(u)\le u^2 /L(u),\qquad
               \Psi(su)\le s^2 \Psi(u)\quad(0<s\le 1).
                                                               \tag{O1}
\]
The upper and scaling follow directly from monotonicity of $L$; for the lower integrate $t\in [u/2,u]$, where $L(t)\le L(u/2)\le C L(u)$. For example \(\log(e^e+2/u)\le\log2+\log(e^e+1/u)\) implies the last comparison. The analogous bound with any fixed $c\ge 1$ shows \(\sup_{u>0}\Psi(cu)/\Psi(u)<\infty\): using (O1) the ratio is at most \(C c^2 L(u)/L(cu)\), and the same double-log argument bounds the last ratio in terms of $c$ only. These facts also describe the critical small-$u$ behavior \(u^2 /\log\log(1/u)\), with the harmless positive offsets making all scales well-defined.

For finite lists of Hilbert-space increments, use the Luxemburg norm
\[
 \|(v_1,\dots,v_m)\|_{\ell^\Psi}
   =\inf\{b>0:\ \sum_{i=1}^m \Psi(|v_i|/b)\le1\}.
\]
It is a norm: homogeneity is immediate; the triangle inequality follows by normalizing the two lists and using convexity and the norm triangle for each coordinate, then taking limiting admissible scales. Inserting zeros has no effect, and single increment norm is \(|v|/\Psi^{-1}(1)\). Define
\[
             V^\Psi(M)=\sup_\pi\|\Delta_\pi M\|_{\ell^\Psi}
\]
over all finite increasing partitions. As with ordinary $r$-variation, it is homogeneous, subadditive under splitting a time interval (clip increment lists at the split), and monotone under increasing the interval.

We now prove the weighted bound of Theorem~\ref{thm:endpoint},
\[
 \|V^\Psi(E_\cdot f)\|_{L^p(w)}
       \le C_p Q_p(w)^{\max(1,1/(p-1))}\|f\|_{L^p(w;H)} .
                                                               \tag{O2}
\]

\subsection*{Deterministic and conditional modular control in trace-clock time}

Use a continuous Hilbert martingale with trace bracket equal to clock time, as in the Hilbert space argument. The following proof also applies to Brownian motion. On a unit trace-time interval, define $O_k(x)$ as in (U1), now using Hilbert norm oscillation, \(k\ge 0\). Its sub-Gaussian tails are uniform conditionally on any starting stopping time, by the exact cosh-supermartingale norm estimate (H1) in the Hilbert space argument.

For any actual partition increment between $s$,$t$ with $h=t-s\in(2^{-k-1},2^{-k}]$, and for \textbf{every} $x\in[s,t]$,
\[
 \frac{\Psi(|M_t-M_s|)}{h}
 \le C\frac{O_k(x)^2}{L(2^{-k/2}O_k(x))}.
\]
If \(O_k(x)\le 2^{k/4}\), then \(L(2^{-k/2}O_k(x))\ge c\log(k+2)\) (for bounded $k$ adjust the absolute $c$). If \(O_k(x)>2^{k/4}\), use \(L\ge 1\). Thus define the nonnegative field
\[
 Y(x)=\sup_{k\ge0}\frac{O_k(x)^2}{\log(k+2)}
       +\sup_{k\ge0}O_k(x)^2 \mathbf{1}_{\{O_k(x)>2^{k/4}\}} .
\]
Indeed (O1), monotonicity of $\Psi$, and $h>2^{-k-1}$ give
\[
 \frac{\Psi(|M_t-M_s|)}h
 \le \frac{\Psi(2^{-k/2}O_k(x))}{2^{-k-1}}
 \le\frac{2O_k(x)^2}{L(2^{-k/2}O_k(x))}.
\]
If $O_k(x)\le2^{k/4}$, then $2^{-k/2}O_k(x)\le2^{-k/4}$; hence $L$ is at least $\log\log(e^e+2^{k/4})\ge c\log(k+2)$, after adjusting the constant for finitely many $k$. In the other case $L\ge1$. These two alternatives bound the ratio by $C Y(x)$ for every $x$ in the interval. Integrate the increment ratio over $[s,t]$ and sum over the actual disjoint partition interiors. This gives simultaneously for every subinterval I of the unit time window, every finite partition within I,
\[
                   \sum_\pi \Psi(|\Delta_\pi M|)
                           \le C\int_I Y(x)\,dx.              \tag{O3}
\]
There is no selected partition dependence on the right. Countable dense partitions suffice for the variation norm by path continuity, but (O3) itself is pointwise for all finite partitions.

For every fixed $x$, uniformly conditional on the starting filtration, $Y$ has moments of every fixed positive order. For the first supremum use
\[
 P\{\sup_k O_k^2/\log(k+2)>a\}\le
       C\sum_{k\ge0}(k+2)^{-ca}\le C'e^{-c'a}
\]
for all sufficiently large a (compare the decreasing series with its integral from 2). For the second supremum the probability of exceeding a is at most
\[
 C\sum_{k\ge0}e^{-c\max(a,2^{k/2})}
       \le C'\,(1+\log(a+2))e^{-c''a}.
\]
Split where \(2^{k/2}\le a\) ($O(\log a)$ terms), then bound the remaining doubly exponential tail by a geometric series. All inequalities hold with conditional probabilities as in (H2). Tonelli and moment inequalities now show \(W=C\int_0^1 Y(x)dx\) has every fixed positive moment, bounded independently of dimension (and conditionally on the start).

For the full unit-window variation, (O1) and (O3) show
\(V^\Psi(M)\le\max(1,\sqrt W)\):
if $W\le 1$ the unit Luxemburg scale works, and if $W>1$, take \(b=\sqrt W\ge1\) and apply \(\Psi(u/b)\le b^{-2}\Psi(u)\) to all increments of every partition. This proves conditional $L^q$ bounds by absolute $C_q$ for trace-time unit windows. For arbitrary horizon $T>0$ after any stopping time $\eta $, rescale time by $T$ and amplitude by \(\sqrt T\). The resulting process again has unit trace-bracket speed, so the homogeneity of the Luxemburg norm gives the true conditional fixed-window estimate
\[
 E[V^\Psi(M;[\eta,\eta+T])^q\mid\mathcal G_\eta]\le C_q^q T^{q/2}
                 \quad(q\ge 1).                                \tag{O4}
\]

\subsection*{Continuity and first crossing}

On any finite trace-time window, (O3) shows more than finiteness: for paths with finite $\int Y$, the modular bound over subintervals $I$ tends uniformly to zero as $|I|\downarrow 0$. For every fixed $b\in (0,1)$, the all-$u$ bound \(\Psi(u/b)\le C_b\Psi(u)\) from the definition of the gauge shows \(V^\Psi(M;I)\le b\) once the right side in (O3) is $\le 1/C_b$. Thus the short-interval Luxemburg variation tends to zero. Covering compact trace time by finitely many unit windows and using variation subadditivity gives continuity of the increasing accumulated \(V^\Psi\) process. This is crucial: finiteness of an arbitrary critical variation gauge alone would not justify first-crossing equality. Adaptedness again follows from dense partitions.

With that continuity, at the first time $\eta $ this variation is $\lambda $, the variation up to a later stopping $\tau $ can exceed $2\lambda $ only if the future variation from $\eta $ to $\tau $ exceeds $\lambda $. On \(\sqrt\tau\le \delta\lambda\) it is bounded by the future deterministic trace horizon \((\delta\lambda)^2\). Apply (O4) conditionally at $\eta $ with $q=2$ and Markov. Writing $U=V^\Psi(M;[0,\tau])$, the conditional estimate is explicitly
\[
 P(U>2\lambda)\le P(\sqrt\tau>\delta\lambda)+C\delta^2P(U\ge\lambda).
\]
For bounded $\tau$, (O4) gives integrability of $U^p$ (use a higher $q$ if $p<1$). Integrate and absorb:
\[
 (2^{-p}-C\delta^2)EU^p\le\delta^{-p}E\tau^{p/2},
 \qquad\delta=\min(1,(2^{-p-1}/C)^{1/2}).
\]
Truncation of $\tau$ and monotone convergence then gives
\[
        \|V^\Psi(M;[0,\tau])\|_p\le C_p\|\sqrt\tau\|_p
                \quad(p>0)
\]
(first truncate $\tau $ so all moments finite). Time-change by the total bracket of an arbitrary continuous Hilbert martingale and classical Hilbert BDG/Doob then give strong $L^p$ terminal estimates for $p>1$, uniformly in dimension. Continuous interpolation of arbitrary finite discrete martingales goes through exactly as in the Hilbert space argument, using no weights in that interpolation. The weak $(1,1)$ proof of the scalar case uses first stopping at ordinary norm $\lambda $, no overshoot for the continuous interpolation, and the $p=2$ endpoint bound. This gives absolute weak type.

Finally apply original-filtration sparsity from the weighted argument with local \(V^\Psi\) rather than \(V^r\), threshold \(K E_\tau|f|\) and $A_r$ replaced by 1. Conditional weak type is the same, local triangle/subadditivity the same, and single crossing overshoot is \(|\Delta M|/\Psi^{-1}(1)\), a fixed factor. The proof of the positive sparse weighted operator is unchanged, yielding (O2). Projection onto increasing finite-dimensional realifications and then finite time horizons gives the full separable Hilbert and infinite-horizon statement, as before (the Luxemburg norms increase under coordinatewise increasing increment lengths, and converge on each finite list by continuity of $\Psi $).

\subsection*{Sharpness of the critical logarithmic-logarithmic power}

For \(0\le\alpha<1\) consider the Young functions
\(\Psi_\alpha(u)=\int_0^u2t/L(t)^\alpha dt\), comparable to \(u^2 /L(u)^\alpha\). We show failure on actual finite Gaussian-increment martingales. Use the dyadic good intervals from the Gaussian lower bound with $J$ levels, \(u=c\sqrt{\log(J+1)}\) and maximal disjoint good intervals covering a fixed positive length with absolute positive probability. Every such interval has length at least $2^{-J}$, and Brownian increment magnitude at least \(u\sqrt{|I|}\). Fix any $b>0$ and set \(a_I=u\sqrt{|I|}/b\). By monotonicity,
\[
 \sum_{\rm maximal\ good}\Psi_\alpha(|\Delta_I B|/b)
 \ge\sum_{\rm maximal\ good}\Psi_\alpha(a_I)
 \ge c\sum_I\frac{u^2  |I|/b^2 }
                    {L(u\,2^{-J/2}/b)^\alpha}
 \ge c_b(\log(J+1))^{1-\alpha}.
\]
Here $c_b,C_b$ are positive constants depending on $b$ and the fixed gauge parameter $\alpha$. The last denominator bound follows by elementary double-log estimate \(L(u\,2^{-J/2}/b)\le C_b\log(J+1)\). All good sets and endpoints belong to the actual dyadic mesh of the finite sampled martingale. For sufficiently large $J$ (depending on fixed $b$), this exceeds one on an event of absolute positive probability. Its terminal $B_1$ has fixed moments, so \(P(V^{\Psi_\alpha}\ge b)\) is bounded below for arbitrarily large choices of $b$ and suitable $J$. Therefore no uniform weak $L^1$ or strong $L^p$ terminal estimate is possible for \(\alpha<1\).

Finally the critical endpoint implies the sharp $r$-growth as a consequence, as well as the direct proof already given: for an increment list normalized \(\sum\Psi(u_i)\le1\), each $u_i\le \Psi^{-1}(1)$, and by (O1)
\[
 \sup_{0<u\le\Psi^{-1}(1)} \frac{u^r}{\Psi(u)}
   \le C\sup_{0<u\le\Psi^{-1}(1)}
                  u^{r-2}L(u)
   \le C\log(2+(r-2)^{-1}) \quad (2<r\le 3).
\]
For $0<u\le e^{-1}$ put \(v=\log(1/u)\), so \(u^{r-2}L(u)\lesssim e^{-(r-2)v}\log(2+v)\). Use \(\log(2+v)\le \log(2+\epsilon^{-1})+\log(1+\epsilon v)\), \(\epsilon=r-2\); the second term is uniformly bounded after multiplying by $e^{-\epsilon v}$. On $e^{-1}<u\le\Psi^{-1}(1)$ both factors are uniformly bounded for $2<r\le3$. Taking the $r$-th root gives \(C A_r\). For $r>3$ use monotonicity.\qed

\Needspace{23\baselineskip}
\section*{Code availability}
The associated Lean formalization project is available at
\href{https://github.com/alizeisnotalice/PTZ-Lean}{github.com/alizeisnotalice/PTZ-Lean}.
The mathematical proofs in this manuscript are presented independently of the extent of the corresponding formalization.

\section*{AI assistance and author responsibility}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision, and \LaTeX{} typesetting. In particular, Codex assisted with the stopped martingale estimates, conditional averaging and critical variation argument. OpenAI ChatGPT assisted with the present revision and typesetting. The authors take full responsibility for the content of this paper.

\end{document}